\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb Q}
\newcommand{\vp}{v_p}
\newcommand{\R}{\mathbb Z_{(p)}}

\title[Central binomial polynomials]{An exact interpolation remainder for central binomial polynomials at prime-power cutoffs}
\date{December 29, 2026}
\hypersetup{pdftitle={An exact interpolation remainder for central binomial polynomials at prime-power cutoffs},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We compute the error of cubic interpolation for the polynomial with coefficients $\binom{2k}{k}/k$ in reversed order. For a cutoff $p^a$, multiplication by $p^{a-1}$ gives an integral expansion whose first omitted term has exact coefficient valuation three for every prime $p\ge5$. Modulo the fourth power of the prime, the correction at every height is the correction at height one evaluated at a Frobenius power of the variable. The same reduction gives the exact precision of a range of longer truncations. We derive the finite identity for every positive integer cutoff.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $t$ be an indeterminate. For an integer $N\ge1$ put
\[
 L_N(t)=\sum_{k=1}^{N-1}\frac{\binom{2k}k}{k}t^{N-k}.
\]
We use the Lucas polynomials $V_0(x,y)=2$, $V_1(x,y)=x$,
$V_{j+2}(x,y)=xV_{j+1}(x,y)-yV_j(x,y)$ and $V_j(x)=V_j(x,1)$. For roots $\alpha,\beta$ of $Z^2-xZ+y$ we have $V_j(x,y)=\alpha^j+\beta^j$ by the recurrence.

Sun and Tauraso \cite[Theorem 1.2]{ST} studied the reciprocal weight at integer parameters. Mattarei and Tauraso \cite[(38), Theorem 7.1, (40)]{MT} give an exact transformation and a polynomial congruence modulo $p^2$ for $L_p$. Our earlier paper \cite[\S4]{PM} used a derivative at a moving upper binomial index and cubic interpolation for the specializations at $2$ and $3$. Its Corollary B already includes the base-three congruence from Sun's Conjecture 5.2 \cite{Sun}. Here we retain the variable and all terms of the interpolation error. The question is how much precision survives when the cutoff is a prime power and denominators can be divisible by $p$.

\subsection{Notation and main results}
For $1\le s<N$ and $j\ge1$ put
\begin{align}
 G_{N,s}(t)&=V_{N-s}(2-t)-2,\nonumber\\
 e_b(s-1)&=[Y^b]\prod_{i=1}^{s-1}(1+Y/i),\qquad
 A_{N,j}(t)=(-1)^j\sum_{s=j}^{N-1}\frac{G_{N,s}(t)}{s}e_{j-1}(s-1).
 \label{columns}
\end{align}
Empty products are one and empty sums are zero. Define $\sigma_N=(-1)^N$ and
\begin{equation}\label{model}
 \begin{aligned}
 M_N(t)={}&2\sigma_N A_{N,1}(t)\\
 &+\frac4N\left(t^N-2V_N(t,t)+\sigma_N(V_N(2-t)-2)\right).
 \end{aligned}
\end{equation}
For $N=p^a$ with $p$ an odd prime, $a\ge1$, write $P=p^{a-1}$. A polynomial congruence means a congruence of every coefficient in $\R$, the rationals with denominator prime to $p$. Let $\nu_p$ of a polynomial be the minimum valuation of its coefficients, with $\nu_p(0)=+\infty$.

\begin{introtheorem}[Fourth digit at every height]\label{A}
For each prime $p\ge5$ and $N=p^a$, $a\ge1$, both $P L_N$ and $P M_N$ belong to $\R[t]$. Moreover
\begin{align}
 P(L_N-M_N)&\equiv -8p^3 A_{p,4}(t^P)\pmod{p^4},\label{four}\\
 \nu_p\big(P(L_N-M_N)\big)&=3.\label{sharp}
\end{align}
The reduction of $P(L_N-M_N)/p^3$ modulo $p$ has degree $(p-4)P$ and leading coefficient $1/3$.
\end{introtheorem}
See \hyperref[proofA]{Section~\ref*{proofA}}. In particular $M_p$ is an approximation modulo $p^3$ at height one. Its error can have higher valuation at a particular value of $t$.

\begin{introtheorem}[Finite remainder]\label{B}
For $j\ge4$ set $c_j=(j-4)2^{j-1}+4$. For every integer $N\ge1$ in $\Q[t]$,
\begin{equation}\label{exact}
 L_N=M_N+2\sigma_N\sum_{j=4}^{N-1} c_j N^{j-1} A_{N,j}.
\end{equation}
For $4\le h<N$, the tail starting with $j=h$ has degree $N-h$ and leading coefficient $2c_hN^{h-1}/h!$.
\end{introtheorem}
The proof in \hyperref[proofB]{Section~\ref*{proofB}} identifies the evaluation at $t=0$ that removes a separate endpoint correction.

For $p\ge5$ and $4\le h\le p$, let
\[
 E_{N,h}=P\left(L_N-M_N+2\sum_{j=4}^{h-1}c_j N^{j-1}A_{N,j}\right).
\]
\begin{introtheorem}[Precision after further corrections]\label{C}
Let $p\ge5$ be prime, $N=p^a$ and $a\ge1$. For $4\le h<p$,
\[
 E_{N,h}\equiv -2c_h p^{h-1} A_{p,h}(t^P)\pmod {p^h}.
\]
For $4\le h\le p$ the precise valuation up to $p$ is
\[
 \min\{p,\nu_p(E_{N,h})\}
 =\min\left(\{p\}\cup\{j-1+\vp(c_j):h\le j<p\}\right).
\]
At height one, removing the cap $p$ on both sides gives equality with the minimum of the displayed set of weights, with an empty minimum taken as $+\infty$.
\end{introtheorem}
The proof in \hyperref[proofA]{Section~\ref*{proofA}} treats ties between distinct weights. They occur already at $p=17$.

\section{Proof strategy and dependencies}
The subtraction in $G_{N,s}$ incorporates the endpoint correction at every order.
\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,every node/.style={align=center,draw,rounded corners=2pt,inner sep=5pt},
 ext/.style={dashed,draw=citeblue}, main/.style={thick,fill=black!6}]
\node[ext] (m) at (-3.2,0) {Endpoint method \cite[\S4]{PM}};
\node (d) at (-3.2,-1.25) {Derivative, Lemma~\ref{der}};
\node (e) at (3.2,-1.25) {Values, Lemma~\ref{val}};
\node[main] (b) at (0,-2.5) {Theorem~\ref{B}\\exact remainder \eqref{exact}};
\node (l) at (3.2,-4) {Lemma~\ref{scale}\\scaled coefficients};
\node (w) at (-3.2,-4) {Weighted tail \eqref{weighted}};
\node[main] (c) at (0,-5.4) {Theorem~\ref{C}};
\node[main] (a) at (0,-6.6) {Theorem~\ref{A}};
\foreach \i/\j in {m/d,d/b,e/b,b/w,l/w,l/c,w/c,c/a}
 \draw[->] (\i)--(\j);
\end{tikzpicture}
\end{center}
The dashed box credits the earlier method. Thin boxes are intermediate steps and shaded boxes are main statements. We prove all identities used below.

\section{A derivative and its interpolation remainder}\label{proofB}
For $s\ge0$ set $f_s(X)=(-1)^s\binom Xs$ using the falling product divided by $s!$. Extend $G_{N,s}$ to $s=0$ by the same formula and set
\[
 U_N(X)=\sum_{s=0}^{N-1}G_{N,s}(t)f_s(X).
\]
For $s\ge1$, the identity $f_s(X)=-(X/s)\prod_{i=1}^{s-1}(1-X/i)$ gives
$[X^j]U_N=A_{N,j}$ for every $j\ge1$.

\begin{lemma}[Two endpoint expansions]\label{der}
In $\Q[t]$ one has
\[
 L_N(t)=2\sigma_N U_N'(2N).
\]
\end{lemma}
\begin{proof}
Put $y=1-x$,
\[
 F_N(w)=\frac12\sum_{k=1}^{N-1}\frac{\binom{2k}k}k w^k,\quad
 B_a(X)=\sum_{j=0}^{N-1}\frac{(a)_j}{j!}X^j,\quad
 (a)_j=\prod_{i=0}^{j-1}(a+i).
\]
In the formal expansion at $x=0$,
\[
 F_N(xy)\equiv-\log(1-x)\pmod{x^N}.
\]
Indeed, with the cutoff removed, differentiating the series in $w$ gives
$((1-4w)^{-1/2}-1)/(2w)$. Substitution of $w=x(1-x)$ and multiplication by $1-2x$ gives $1/(1-x)$, using the square root with constant one. The constant terms agree. Terms with $k\ge N$ contain $x^N$.
Now $B_a(x)\equiv (1-x)^{-a}\pmod{x^N}$. It follows that
\begin{equation}\label{end}
 F_N(xy)=\left.\partial_a\big(y^N B_a(x)+x^N B_a(y)\big)\right|_{a=N}.
\end{equation}
In fact the first term after differentiation matches the logarithm at zero and the second is divisible by $x^N$. Symmetry gives the same agreement modulo $y^N$. These factors are coprime, and the two polynomials have degree at most $2N-1$.

Introduce an indeterminate $z$ with $x=-z/(1-z)$ and $y=1/(1-z)$. Then $t=(xy)^{-1}=2-z-z^{-1}$. Define
\[
 D_a(z)=(1-z)^N B_a(-z/(1-z)).
\]
Each term has a factor $1-z$ and degree at most $N$. Below degree $N$ its coefficients equal those of $(1-z)^{N+a}$, by the binomial expansion at zero. Thus $D_a(1)=0$ fixes the last coefficient and
\[
 D_a(z)=\sum_{s=0}^{N-1}f_s(N+a)(z^s-z^N).
\]
Replacing $z$ by $z^{-1}$ exchanges $x$ and $y$. Multiplying the expression in parentheses in \eqref{end} by $t^N$ gives
\begin{align*}
 x^{-N}B_a(x)+y^{-N}B_a(y)
 &=\sigma_N\big(z^{-N}D_a(z)+z^N D_a(1/z)\big)\\
 &=\sigma_N\sum_{s=0}^{N-1} f_s(N+a)(z^{s-N}+z^{N-s}-2).
\end{align*}
The last parenthesis is $G_{N,s}$, since $z+z^{-1}=2-t$. Differentiate at $a=N$ and use $2t^NF_N(1/t)=L_N(t)$. Substitution of the nonconstant rational function $2-z-z^{-1}$ is injective on $\Q[t]$, so the identity holds as a polynomial.
\end{proof}

\begin{lemma}[Values at the three interpolation nodes]\label{val}
One has
\[
 U_N(0)=V_N(2-t)-2,\quad U_N(N)=\sigma_N V_N(t,t),\quad
 U_N(2N)=\sigma_N t^N .
\]
\end{lemma}
\begin{proof}
At zero only $s=0$ contributes. Extend $G_{N,s}$ to $s\le2N$ using $z^{N-s}+z^{s-N}-2$, so $G_{N,N}=0$. For $m=N,2N$, binomial expansion yields
\[
 \sum_{s=0}^m f_s(m)G_{N,s}
 =z^N(1-z^{-1})^m+z^{-N}(1-z)^m.
\]
The constant $-2$ has zero sum. At $m=N$ the right side is $\sigma_N((1-z)^N+(1-z^{-1})^N)$. The bases have sum and product equal to $t$, giving the second assertion. At $m=2N$ the summands at $s$ and $2N-s$ coincide. The right side is $2(-t)^N$ because $(1-z)^2/z=-t$. Dividing by two gives the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Apply the functional
\[
 \mathcal D_N f=f'(2N)-f'(0)-\frac2N\big(f(2N)-2f(N)+f(0)\big).
\]
It annihilates $1$ and $X$. For $j\ge2$,
\[
 \mathcal D_N X^j=N^{j-1}\big(j2^{j-1}-2(2^j-2)\big).
\]
The factor vanishes for $j=2,3$, and equals $c_j$ thereafter. Multiplying the identity for $U_N$ by $2\sigma_N$, Lemmas~\ref{der} and \ref{val} give exactly \eqref{model} and \eqref{exact}. The first summand in \eqref{columns} has $s=j$, with $e_{j-1}(j-1)=1/(j-1)!$. Since $V_{N-j}(x)$ is monic for $j<N$, its contribution has degree $N-j$ and leading coefficient $\sigma_N/j!$. All later summands have smaller degree. As $c_h>0$ for $h\ge4$, the first term in the tail gives its claimed degree and leading coefficient.
\end{proof}

\section{The scaled coefficients and the precision of the tail}\label{proofA}
Let $N=p^a$ and $P=p^{a-1}$. The highest power of $p$ dividing any integer in $[1,N-1]$ is $P$. The indices at which this occurs control the first surviving digit of every coefficient in the interpolation variable.

\begin{lemma}[Reduction of a scaled coefficient]\label{scale}
For an odd prime $p$ and each $j\ge1$, $B_{N,j}=P^j A_{N,j}$ belongs to $\R[t]$ and
\begin{equation}\label{scaling}
 B_{N,j}(t)\equiv
 \begin{cases} A_{p,j}(t^P),& j<p,\\
 0,& j\ge p
 \end{cases}\pmod p.
\end{equation}
For $1\le j<p$, the first reduction in \eqref{scaling} has degree $(p-j)P$ with leading coefficient $-1/j!$.
\end{lemma}
\begin{proof}
In \eqref{columns} a summand of $B_{N,j}$ is a sign times $G_{N,s}$ multiplied by
\[
 \frac P{s}\prod_{\ell=1}^{j-1}\frac P{i_\ell},
 \qquad 1\le i_1<\cdots<i_{j-1}<s<N.
\]
All factors are integral at $p$. A contribution survives modulo $p$ only if the $j$ distinct indices are all multiples of $P$. There are precisely $p-1$ such indices. On writing $s=P b$ and $i_\ell=P u_\ell$, the scalar becomes $1/(b\prod_\ell u_\ell)$. For the polynomial factor use
\[
 V_{(p-b)P}(2-t)=V_P\big(V_{p-b}(2-t)\big)
 \equiv V_{p-b}(2-t^P)\pmod p.
\]
The equality follows from the two roots with product one, and the congruence from raising their sum to the $P$-th power in characteristic $p$. The resulting identity of symmetric functions is a polynomial identity. Subtracting two gives the desired factor, proving \eqref{scaling}. The leading coefficient computation for Theorem~\ref{B} at $N=p$ gives $-1/j!$, a unit for $j<p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
Since $N$ is odd, \eqref{exact} gives
\begin{equation}\label{weighted}
 E_{N,h}=-2\sum_{j=h}^{N-1} c_j p^{j-1}B_{N,j}.
\end{equation}
Every term with $j>h$ belongs to $p^h\R[t]$. Using Lemma~\ref{scale} at $j=h<p$ gives the congruence. For the valuation formula, all terms with $j\ge p$ are zero modulo $p^p$, including $j=p$ by the extra factor in \eqref{scaling}. If every weight $j-1+\vp(c_j)$ for $h\le j<p$ is at least $p$, the asserted minimum equals $p$. Otherwise divide by $p^\lambda$, where $\lambda$ is the smallest weight. Only terms of that weight remain modulo $p$. Their scalar multipliers $-2c_j/p^{\vp(c_j)}$ are units, and the corresponding reductions have distinct degrees $(p-j)P$. The term of largest degree cannot cancel. This proves equality with $\lambda$. At height one the terms $j\ge p$ are absent, so the same argument works without the cap, including the empty tail.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
The coefficients of $P L_N$ are integral at $p$ since $P/k$ is integral for $1\le k<N$. Taking $h=4$ in \eqref{weighted} proves integrality of $P M_N$ as well. Now $c_4=4$ and $4<p$, so the first term of the error modulo $p^4$ is \eqref{four}. Its reduction after division by $p^3$ has leading coefficient $(-8)(-1/4!)=1/3$ by Lemma~\ref{scale}. This is a unit for $p\ge5$, establishing \eqref{sharp}.
\end{proof}

\section{Examples and limits of the precision statement}
At height one, writing $H=\sum_{s=1}^{p-1}1/s$, we have
\[
 M_p=2\sum_{s=1}^{p-1}\frac{V_{p-s}(2-t)}s-4H
 +\frac4p\big(t^p-2V_p(t,t)-V_p(2-t)+2\big).
\]
Centering $G_{N,s}$ absorbs an exceptional constant at five. Indeed,
\[
 \sum_{s=4}^{p-1}\frac{e_3(s-1)}s=e_4(p-1)
 \equiv-\mathbf1_{p=5}\pmod p\qquad(p\ge5).
\]
The equality groups four-element subsets by largest member. The polynomial $\prod_{i=1}^{p-1}(1+Y/i)$ has the same roots and constant term as $1-Y^{p-1}$ modulo $p$. Thus the uncentered fourth-digit correction is
\[
 -8p^3\sum_{s=4}^{p-1}\frac{V_{p-s}(2-t)}s e_3(s-1)-16p^3\mathbf1_{p=5}.
\]
At $p=5$, $A_{5,4}(t)=-t/24$, so
\[
 L_5-M_5=125t/3,\qquad 5(L_{25}-M_{25})\equiv 125t^5/3\pmod{625}.
\]
The first tail has just one term. At $p=3$ there is no fourth column at height one, giving $L_3=M_3$. At higher powers of three Lemma~\ref{scale} makes every column with $j\ge4$ vanish modulo three after scaling, so \eqref{exact} gives at least four digits there.

For $p=17$, $h=6$, the constants $c_6=68$ and $c_7=196$ have valuations one and zero. Both terms have weight six. Their degrees modulo $17$ after division by $17^6$ are $11P$ and $10P$. Thus $\nu_{17}(E_{N,6})=6$. This conclusion concerns polynomial content. At $t=0$ the entire remainder vanishes. At heights above one we leave the exact valuation beyond the cap in Theorem~\ref{C} undetermined.

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N18/code}.

The accompanying \texttt{verify.py} constructs the signed binomial polynomials by multiplication over the rationals. It compares both sides at every coefficient for $1\le N\le40$, and checks the scaled coefficients and successive tails on the prime powers in the log. The optional CUDA C++ program \texttt{gpu/residues.cu} at the archive root tests the height-one fourth digit using the Lucas recurrence, the central binomial recurrence and running elementary symmetric sums. For $5\le p\le73$ and $-32\le t\le95$ the $2\,432$ evaluations agree with the direct sums and with a host replay. The code takes the numerator in \eqref{model} modulo $p^5$ before dividing by $p$.

\section*{Provenance statement}
The article develops earlier work of the authors. OpenAI tools assisted with the derivations, exposition, auditing and computational checks. No independent human review or formal verification of this version is claimed.


\begin{thebibliography}{9}
\bibitem{ST} Z.-W. Sun and R. Tauraso, New congruences for central binomial coefficients, Adv. Appl. Math. \textbf{45} (2010), 125--148. \href{https://arxiv.org/abs/0805.0563}{arXiv:0805.0563}.
\bibitem{MT} S. Mattarei and R. Tauraso, Congruences for central binomial sums and finite polylogarithms, J. Number Theory \textbf{133} (2013), 131--157. \href{https://arxiv.org/abs/1012.1308}{arXiv:1012.1308}.
\bibitem{PM} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, Two interpolation formulas for central binomial sums modulo a prime cube, preprint (2026). \href{https://hexagonmath.org/2612.09697v1}{HexagonMath 2612.09697v1}.
\bibitem{Sun} Z.-W. Sun, On congruences related to central binomial coefficients, J. Number Theory \textbf{131} (2011), 2219--2238. \href{https://arxiv.org/abs/0911.2415v16}{arXiv:0911.2415v16}.
\bibitem{Code} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Exact computations for nine papers on binomial sums, supercongruences and Hurwitz stability}, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}.
\end{thebibliography}
\end{document}